\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Point fields from conformal nets in three or more dimensions},pdfauthor={Bodi Shaibat},
 pdfsubject={Mathematical physics. Proposed proof. Revision 1.2},
 pdfkeywords={conformal nets, point fields, modular theory, algebraic quantum field theory}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\Dom}{\mathcal D}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Point fields from conformal nets in three or more dimensions}{opening}
\begin{center}
{\LARGE\bfseries Point fields from conformal nets\\[3pt]in three or more dimensions\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, revision 1.2\quad $\cdot$\quad 17 December 2026\par}
\end{center}

\begin{abstract}
We propose a reconstruction of local quantum fields from a bosonic conformal vacuum
net on the covering cylinder in spacetime dimension at least three. Under positive
energy, local cyclicity, geometric modular implementation and double-cone duality,
each vector in a bounded interval of conformal energy labels a point field. We allow
continuous spectrum and arbitrary multiplicity. No stress tensor is assumed. The key
estimate converts spectral cancellation of the modular vacuum vector into bounds on
energy rectangles of a shrinking observable. Choosing the cancellation depth after
fixing the cost of a local time filter accommodates a logarithmic loss in three
spacetime dimensions. We give an asymptotic expansion in energy-weighted norms,
construct a common smooth domain for products and give an argument for recovery of
the original local algebras from the closed smears.
\end{abstract}
\tableofcontents
\section{Introduction and main result}
A local algebra describes the bounded observables in a region. A field is localized
more sharply, but in general it becomes an operator only after smearing. Can one
start from the algebras and construct fields whose smears recover those same
algebras? The question is particularly delicate when an energy interval contains
infinitely many independent vectors. Choosing fields one eigenvector at a time and
summing the resulting estimates need not give a field for an arbitrary vector in the interval.

\head{Related work.}
Brunetti, Guido and Longo~\cite{bgl} treat geometric modular action and duality. We
use the modular quarter-power formula of Buchholz, D'Antoni and Longo~\cite{bdl}. In
the chiral setting, J\"or{\ss}~\cite{jo} constructs charged fields and Henriques and
Tener~\cite{ht} associate a unitary vertex operator algebra to a conformal net.
Bostelmann~\cite{bost,bope} obtains point fields and product expansions under
microscopic phase-space conditions. Here we work directly with spectral intervals in
higher dimensions. Xu's local measurement and separation arguments~\cite[App.~D]{xu}
motivate the estimates in Sections~\ref{sec:cylinder} and~\ref{sec:filter}.

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 81T05. Secondary 46L60, 46L10.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research. OpenAI Codex
developed the arguments and drafted the manuscript. ChatGPT assisted with review,
editing and typesetting. The proof awaits independent specialist review.
\end{minipage}
\clearpage
\hypertarget{assumptions}{}\noindent\textbf{Hypotheses.}\enspace
Put $D=d+1\ge3$ and use the unit covering cylinder $\mathbb R\times S^d$. We work
with the following data throughout.
\begin{enumerate}\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}\setlength{\topsep}{6pt}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item An isotone local net $O\mapsto\mathcal M(O)$ of von Neumann algebras for
double cones on $\mathcal H$, covariant under a strongly continuous unitary
representation $U$ of the connected covering conformal group. Locality is ordinary
bosonic commutation. The invariant unit vector $\Omega$ is cyclic for each nonempty
double cone and unique up to scalars among flat translation-invariant vectors.
\item The flat translation spectrum lies in the closed forward cone. Write $H$ for
flat energy and $K$ for the future time special conformal generator conjugate to
$H$. Conformal time has generator $L=(H+K)/2$ on smooth vectors, with $U(t)=e^{itL}$
for cylinder time. We use the positive generators $H,K,L$.
\item The modular unitaries coincide with the geometric implementers. For the unit
cone $O$, $\Delta_O^{it}=U(b_{-2\pi t})$ with $b_s$ as in Section~\ref{sec:bands},
and we assume the conjugate identity for each double cone. Duality is imposed on the
covering cylinder. The commutant of each cone algebra is the algebra of its opposite
cone, generated by interior subcone algebras. The argument only uses generation of
the commutant by cones strictly spacelike to the given cone. The vacuum is
separating by locality and cyclicity. A complement restricted to one flat chart need
not suffice.
\end{enumerate}
Write $F_b=P^c_b=\mathbf1_{[0,b]}(L)$, $V_b=F_b\mathcal H$, $V=\bigcup_{b\ge0}V_b$ and
$\Dom=\bigcap_{n\ge0}\operatorname{Dom}(1+L)^n$ with its graph seminorms. The inner
product is linear in the second slot. For the unit double cone $O$ at the flat
origin set $\mathcal M=\mathcal M(O)$, write $\Delta_O,J$ for its modular data and
put $\theta(A)=\Delta_O^{1/4}A\Omega$. The flat dilation $D_r:x\mapsto rx$ induces
$\delta_r=\operatorname{Ad}U(D_r)$.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Theorem 1 (proposed reconstruction)}{result.1}
\begin{theorem}[proposed reconstruction]\label{main}
There is a linear map $v\mapsto X_v(0)$ from $V$ to continuous sesquilinear forms on
$\Dom$, injective by the normalization
\[
 e^{-H}X_v(0)\Omega=U(D_2)e^{-K}v .
\]
The left side is understood by time convolution on distributions. It does not
presume a point vector in Hilbert space. For $v\in V_b$, $p\ge1$, $p>2b$,
\[
 \|X_v(0)\|_{[p]}\le C_{b,p}\|v\|,\qquad
 \|Z\|_{[p]}=\sup_{t\ge1}t^{-p}\|F_tZF_t\|.
\]
For each $k>0$ there exists $q<\infty$ such that, uniformly for $A\in\mathcal M$ and $0<r\le1$,
\[
 \big\|\delta_r A-X_{r^L\mathbf1_{[0,k)}(L)\theta(A)}(0)\big\|_{[q]}
 \le C_k r^k\|A\|.
\]
The fields transform covariantly with finite Lorentz multiplets for individual
labels. Smooth compact smears with labels in a fixed $V_b$ preserve $\Dom$, commute
there for spacelike separated supports, and are closable. Their closures generate
exactly the given local von Neumann algebras in the sense of affiliation. In
cylinder rotation frames constant labels suffice. In flat translation frames the
fields have tempered vacuum distributions at every fixed order.
\end{theorem}

\head{Scope.}
A label need not be an eigenvector of $L$. Thus the conclusion makes no assertion
about unsmeared eigenfields at points of a continuous spectrum. Neither a
finite-rank phase-space approximation nor a stress tensor enters the hypotheses. The
constants at fixed dimension, bands, charts and test seminorms are independent of
multiplicity. The exponent $q$ can increase with $k$, so no pointwise convergence of
a series at fixed radius follows.

\head{Structure of the proof.}
Lemma~\ref{lift} prepares a prescribed projection of $\theta(A)$ without controlling
its high-energy remainder. Lemmas~\ref{filter} and~\ref{cancel} control the effect
of this remainder after dilation. Matching the prepared vectors at successive radii
gives the Cauchy sequence of forms in Proposition~\ref{forms}. Proposition~\ref{inf}
identifies the Lie action. Finally, Lemmas~\ref{aff} and~\ref{density} supply
affiliation and cyclicity, the two ingredients in the recovery of the net in
Proposition~\ref{recover}.

\Needspace{7\baselineskip}\section{A local estimate on the cylinder}\label{sec:cylinder}
The comparison below uses the compact sphere to iterate an estimate on the flat
chart. This is where the restriction $d>1$ first enters. We use $H\le 2L$ in form
sense, initially on smooth vectors and then by the core argument in Section~\ref{sec:bands}.
\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 2 (small local measurements)}{result.2}
\begin{lemma}[small local measurements]\label{cyl}
Write $\omega(A)=\langle\Omega,A\Omega\rangle$.
For a contraction localized in a cylinder double cone of radius $r$ with center at
time zero, and $0<r<r_0(d)$,
\begin{equation}
 \|P^c_E (A-\omega(A))P^c_E\|
 \le
 \begin{cases}
 C\sqrt{E r(1+|\log r|)}, & d=2,\\
 C_d\sqrt{E r}, & d>2 .
 \end{cases}                                               \label{eq:cyl}
\end{equation}
Here $E$ is cylinder energy. Only smallness for each fixed cutoff is needed. This is
a cylinder estimate. A two-cap variant is used in the companion paper \emph{Counting
states in conformal nets by measurements on separated caps}.
\end{lemma}

\begin{proof}[Proof. Bounded point observables are scalar]
The intersection of the shrinking double-cone algebras at a fixed point is scalar
for $d>1$. For a self-adjoint element $A$ there, the vacuum commutator of $A$ with
its translates vanishes for $|\mathbf x|>|t|$ and is bounded by $2\|A\|^2$. Its
vacuum two-point function has a finite positive spectral measure $\mu$ from
$A\Omega$. Integrate the commutator against $g(\mathbf x)\partial_t f_\epsilon(t)$
with $g$ a real Gaussian, $f_\epsilon(t)=\epsilon^{-1} f(t/\epsilon)$, and $f$
smooth even compact with nonnegative transform and integral one, for instance an
autocorrelation. Its absolute value is at most $C\epsilon^{d-1}$ by volume. Fourier
transformation gives, up to a constant phase,
\[
           2\int p^0\widehat f(\epsilon p^0)\widehat g(\mathbf p)\,d\mu .
\]
Fatou's lemma shows support only at zero energy. Thus $A\Omega$ is a multiple of the
vacuum. Locality and cyclicity in a spacelike region identify $A$ itself. In
particular for any norm compact set of vectors, the centered expectations of
contractions in shrinking cones tend uniformly to zero on that set. Otherwise use
weak operator compactness of the unit ball, nested weakly closed algebras and a
finite norm net of vectors. This argument supplies no uniform rate by itself.

\head{Positive generator.}
For $G\ge0$ self-adjoint and $B=B^*$ bounded, twice norm differentiable under
$\operatorname{Ad} e^{itG}$, set
$M=\|[B,[G,B]]\|$. Then
\begin{equation}
 |\langle v,i[G,B]v\rangle|^2
 \le 2 M\|v\|^2\langle v,Gv\rangle .
 \label{eq:kick}
\end{equation}
For $v\in\operatorname{Dom}G$, expand $\langle e^{itB}v,G e^{itB}v\rangle$.
Boundedness of $[G,B]$ gives invariance of this domain, for example by summing the
exponential in its graph norm. The first derivative at zero is $\langle
v,i[G,B]v\rangle$. The second derivative is the expectation of $[B,[G,B]]$ on the
moved vector. Positivity for every real $t$ implies the quadratic upper bound with
coefficient $M\|v\|^2/2$ is nonnegative on the line. This proves \eqref{eq:kick},
including $M=0$.
Pass to the form domain by spectral truncation of the input. We use $G=H+P_j$ and
$H-P_j$, with $P_j$ the spatial momentum, and take their difference. Both generators
lie between zero and $2H$.

\head{Comparing a contraction to a distant spatial average.}
For a unit vector $\psi$ of mean cylinder energy at most $E$, all flat translations
over coordinate distances $u$ change the vector by at most $C\sqrt{E|u|}$. Indeed
$|e^{ip\cdot u}-1|^2\le C p^0 |u|$ on the spectral cone. This holds also on the
entire compact rotation orbit of $\psi$. Center the cone at the north pole by such a
rotation. In flat coordinates it has radius at most $Cr$. Smooth a self-adjoint $A$
in all flat coordinates with a probability bump at scale $r$, obtaining $A_0$ with
derivatives of order one bounded by $C/r$. For a real spatial test $f$ put $B=\int
f(x)\alpha_{(0,x)} A_0\,d^d x$. The mean-energy version of \eqref{eq:kick} gives
\[
 |\langle\psi,i[P_j,B]\psi\rangle|
 \le C\sqrt{E r^{d-1}}\ \|f\|_2 .
\]
Indeed for $G=H\pm P_j$ locality makes the double commutator vanish outside
$|\mathbf x-\mathbf y|\le Cr$ in the double integral. The derivative costs $C/r$. Hence
\[
 \|[B,[G,B]]\|\le \frac{C}{r}\int_{|z|\le Cr}
 \int |f(x)f(x+z)|\,d^dx\,d^dz
 \le C' r^{d-1}\|f\|_2^2 .
\]
Use $\langle G\rangle_\psi\le4E$ and subtract the two first commutators.

Let $a_r$ be a smooth radial spatial probability supported in a ball of radius $r$,
a fixed profile rescaled. Let $b$ be another smooth radial spatial probability
supported in a fixed distant annulus $R<|\mathbf x|<2R$. Use the vector field
\[
 f(\mathbf x)=\frac{\mathbf x}{|S^{d-1}|\,|\mathbf x|^d}
     \int_{|\mathbf y|<|\mathbf x|}(a_r-b)(\mathbf y)\,d^dy .
\]
It is smooth, compactly supported, has divergence $a_r-b$ and $L^2$ norm at most
$C\sqrt{1+|\log r|}$ for $d=2$, or $C_d r^{1-d/2}$ for $d>2$. This follows by the
radial integral of $u^{1-d}$ above $r$ and linear behavior at zero. Integrating by
parts and summing the translation estimates controls the difference of the averages.
Undo the common spacetime smoothing in expectation and remove the initial spatial
smoothing at extra cost $C\sqrt{Er}$. The result bounds the difference between
$\langle A\rangle_\psi$ and the average of $\langle\alpha_{(0,x)}A\rangle_\psi$
against $b$ by the right side of \eqref{eq:cyl}, with fixed constants.

\head{Iterating toward the point.}
Each distant translate is localized in a cylinder double cone of radius at most
$r/2$ centered on the time-zero sphere for a sufficiently large fixed $R$ and small
fixed $r_0$. In flat coordinates at $t=0$ the conformal scale is $2/(1+|\mathbf
x|^2)$. More explicitly cylinder null coordinates are $2\arctan(t\pm|\mathbf x|)$,
so on the translated diamond the time and radial increments are $O(r/R^2)$ and the
spherical transverse increment has the same order by stereographic projection. Bound
the sum of the time increment and spherical distance. The radius conversion at the
initial pole is bounded uniformly for $r<r_0$. Rotate the center back using the compact group.

For the fixed compact rotation orbit of $\psi$, take the supremum of centered
expectations over that orbit and contractions at the pole of radius at most $r$. The
comparison gives this supremum bounded by the one at $r/2$ plus the error just
proved. Iterate. The residual vanishes by the point-intersection argument for this
orbit. The sum of errors is bounded by the stated expression since $\sum
2^{-j/2}\sqrt{1+j}<\infty$. The constants are independent of the orbit. Use the
self-adjoint variational principle and real and imaginary parts to conclude the
proof.\end{proof}

\Needspace{7\baselineskip}\section{Energy bands and modular coordinates}\label{sec:bands}
\head{Lie generator bounds.}
The real orbit of the time element generating $L$ spans the Lie algebra by
simplicity. The closed convex cone generated by that orbit contains $L$ in its
interior. To see this, average an orbit element over the compact adjoint action of
cylinder time and spatial rotations. The fixed subspace is the line of $L$. For
orbit elements near $L$ the average is a positive multiple of $L$. A supporting
functional annihilating $L$ and nonnegative on the orbit would vanish on a
neighborhood of $L$ in the orbit by the average, hence on the orbit by analyticity
and connectedness. This contradicts spanning. Thus any fixed Lie algebra vector is
bounded on both sides in this order by multiples of $L$. In a positive-energy
representation take matrix elements first on smooth vectors and use a form core for
$L$. Smooth vectors are a core, for example by first applying a smooth convolution
in cylinder time to approximate in the graph norm and approximating its input by
group-smooth vectors. Compactly supported time tests suffice. This proves the form
inequalities by closure for every positive conjugate of $L$.
Write $\mathrm dU$ for the infinitesimal representation, extended complex linearly.
The adjoint cylinder-time action on the complexified Lie algebra has weights
$0,\pm1$ from the standard matrix representation of $\mathfrak{so}(2,D)$.
Approximate any vector in $V_b$ in norm by group-smooth vectors with spectrum in
$[0,b+\varepsilon]$. Apply a smooth compact spectral cutoff, equal to one through
$b$, to a smooth approximating sequence. Its time kernel is Schwartz and the adjoint
time action on the Lie algebra is bounded, so it preserves smoothness. On these
vectors the Lie components with time weights $0,\pm1$ have spectral transfer equal
to their weights by conjugation under time. The common form estimates just obtained
on the enlarged output band and polarization therefore bound each generator on the
approximants by $C(1+b+\varepsilon)$ times the vector norm. Repeat on the
successively enlarged bands for products. For every word length the estimates also
apply to differences. The group orbits converge with every fixed number of
derivatives on compact coordinate sets by the adjoint matrices. This proves
smoothness, all the Lie bounds and, on letting $\varepsilon\downarrow0$, the
spectral transfer on $V_b$.
Consequently
\begin{equation}
 \|(1+H)^m F_t\|\le C_m(1+t)^m\quad(m=0,1,\ldots) .\label{eq:liepow}
\end{equation}
These estimates also show that $\Dom=\mathcal D_G^\infty$. For instance the
orthogonal sum over unit bands converges after any fixed number of generators by
using two additional powers on the input. Differentiation of group translates of the
partial sums converges locally uniformly, using the adjoint matrices on compact
sets. The converse holds by cylinder time. Translations by $x$ in the flat chart
have polynomial cost in $|x|$ in each such graph estimate since the adjoint
translation matrices are polynomials.

Here $\mathcal D_G^\infty$ denotes group-smooth vectors.
\head{The vacuum embedding.}
The map $\theta$ is linear, has dense range and obeys
\[
   \|\theta(A)\|\le\|A\|,\qquad \theta(A^*)=J\theta(A).
\]
Use the Tomita graph core, the spectral theorem and the polar decomposition of the
Tomita operator. The range remains dense for group-smoothed operators strictly
inside $O$. Indeed contract slightly and then smooth, approaching $A$ strongly with
its adjoint and hence in the indicated vacuum graph. Dense range before this
approximation follows because the domain of $\Delta_O^{1/2}$ is a core for
$\Delta_O^{1/4}$ and the latter has dense range.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 3 (modular and flat time)}{result.3}
\begin{lemma}[modular and flat time]\label{modular}
For $0<r\le1$ and $A\in\mathcal M$,
\begin{align}
                  \theta(\delta_r A)&=r^L\theta(A),          \label{eq:theta}\\
 e^{-H}A\Omega&=W\theta(A),\qquad W=U(D_2)e^{-K}.            \label{eq:wh}
\end{align}
The bounded operator $W$ is injective and has dense range. The first identity
implies $J$ commutes with the spectral projections of $L$.
\end{lemma}

\begin{proof}
For \eqref{eq:theta} use the modular quarter-power formula of Buchholz, D'Antoni and
Longo \cite[Thm.~2.3]{bdl}, including the universal covering case. Their first
interval is $(0,\infty)$ and second is $(-1,1)$. Rotate by the fractional linear
transformation $x\mapsto(x-1)/(x+1)$ fixing $i$. This sends the first interval to
$(-1,1)$, and the vector field $(1-x^2)/2$ of the second flow to $-x$. Thus the
middle unitary in their formula is $U(D_{\exp(-2\pi s)})$ and the right hand side
$e^{-2\pi s L}$. In particular the formula holds on $\theta(A)$ since $\delta_r A$
is in $\mathcal M$ by isotony. The adjoint rule and density give the assertion about $J$.

We include a direct check of the endpoint relation \eqref{eq:wh}. On the time conformal subgroup write
\[
 \tau_z(x)=x+z,\quad k_z(x)=x/(1-zx),\quad
 b_t(x)=\frac{x+\tanh(t/2)}{1+x\tanh(t/2)} .
\]
The generators of $\tau,k$ are $H,K\ge0$, and $U(b_t)=\Delta_O^{-it/(2\pi)}$. For
real $|z|<1$ the exact factorization, with lifts fixed at zero, is
\[
                 \tau_z=D_{1-z^2}\, k_z\, b_{2\operatorname{artanh} z}.
\]
Take the matrix element with input $\xi\in\operatorname{Dom}\Delta_O^{1/4}$ and test
vector with compact spectral support for the dilation generator. In the open upper
half unit disk continue the two sides. On the left use $e^{izH}$. On the right move
$U(D_{1-z^2})$ onto the test vector, using the conjugate argument for the
anti-linear bra. The logarithm of $1-z^2$ is single valued there and the dilation
spectral support is compact. The remaining factors are $e^{izK}$, a contraction, and
$\Delta_O^{-i\operatorname{artanh}(z)/\pi}$ on $\xi$. The real part of its exponent
is between zero and $1/4$ since $(1+z)/(1-z)$ is in the open first quadrant. The
analytic scalar functions agree by continuous equality on a real interval and
reflection of their difference. Take $z\to i$ along the imaginary axis, using the
spectral theorem at the endpoint. We obtain
\[
                     e^{-H}\xi=U(D_2)e^{-K}\Delta_O^{1/4}\xi .
\]
Density of the test vectors suffices. This also proves the statement about $W$.\end{proof}

\Needspace{7\baselineskip}\section{Preparing an entire spectral interval}\label{sec:lift}
\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 4 (bounded lifting)}{result.4}
\begin{lemma}[bounded lifting]\label{lift}
For every $b\ge0$ and $v\in V_b$ there is an $A\in\mathcal M$ with
\begin{equation}
 F_b\theta(A)=v,\qquad \|A\|\le C_b\|v\| . \label{eq:lifter}
\end{equation}
The statement holds also for an open upper endpoint. The choice of lift need not be linear.
\end{lemma}

\Needspace{11\baselineskip}
\begin{proof}[Proof. Approximate preparation]
Use $E=\max(1,b)$.
Choose a small cone $O$ strictly inside the unit cone such that the right hand side
of \eqref{eq:cyl} at $E$ is at most $1/1024$. This is a fixed choice across the
class. For any unit vector $v\in V_b$, one can find $w$ with
\[
      \|v-w\|\le1/16,\qquad
      \|S_O w\|=\|\Delta_O^{1/2}w\|\le K_E
\]
for a common finite $K_E\ge1$, with $S_O$ the closed Tomita operator. Indeed
convolve the unitary modular orbit of $v$ with a centered Gaussian of sufficiently
small fixed width $\sigma$. The bound $\|(\log\Delta_O)F_E\|\le C_O(1+E)$ from
geometric modular action and the Lie estimates gives the approximation uniformly.
The vector is
$w=\exp[-\sigma^2(\log\Delta_O)^2/2]v$,
so one may take $K_E=\exp(1/(8\sigma^2))$ by maximizing the scalar exponent.

The graph of $S_O$ is the closure of the pairs $(T\Omega,T^*\Omega)$ for
$T\in\mathcal M(O)$. Choose such a $T$ with
\[
       \|T\Omega-v\|\le 1/8,\qquad \|T^*\Omega\|\le 2K_E .
\]
We have no bound on $\|T\|$. Put $M=M_b=64K_E$ and $Q=\mathbf1_{(M^2,\infty)}(TT^*)$. Then
\[
 \|P^c_E Q\|^2\le\omega(Q)+1/1024
                \le (2K_E/M)^2+1/1024 =1/512 .
\]
Consequently $T'=(1-Q)T$ has norm at most $M$ and
\[
    \|P^c_E T'\Omega-v\|
                  \le 1/8 +(9/8)/\sqrt{512} <1/4.
\]
As $F_b\le P^c_E$, this also bounds the projected error at $b$. In particular
$\|T'\Omega\|\le9/8$. We now return to the notation $O$ for the unit cone.

\head{Exact preparation after projection.}
Now use the modular flow of the \emph{unit} cone. Write $G=\log\Delta_O$, take a
smooth compactly supported real function $\chi$ between zero and one equal to one on
$[-1,1]$, and choose $R$ so large that
\[
       \|(1-\chi(G/R))F_b\|\le 1/8 .
\]
Indeed $\|G F_b\|\le C(1+b)$ by geometric modularity and the Lie bounds. Choose $f_R$ with
$\int f_R(t)e^{itx}\,dt=e^{-x/4}\chi(x/R)$.
It is Schwartz. The weak integral
\[
             B=\int f_R(t)\Delta_O^{it}T'\Delta_O^{-it}\,dt
\]
belongs to $\mathcal M$, has norm at most $M_b\|f_R\|_1$ and satisfies
$\theta(B)=\chi(G/R)T'\Omega$ exactly by spectral calculus. Therefore
\[
             \|F_b\theta(B)-v\|
             \le 1/4+(9/8)/8<1/2 .
\]
Here $\|F_b(1-\chi(G/R))\|\le1/8$ by taking adjoints. This bound multiplies
$\|T'\Omega\|$ even though $F_b$ need not commute with $G$. Repeat on the normalized
residuals, multiply each lift by the residual norm, and sum in operator norm. This
gives \eqref{eq:lifter} with $C_b=2M_b\|f_R\|_1$. The same proof works for a smaller
spectral subspace by projecting the resulting identity. \end{proof}

The estimate is deliberately inefficient in $b$. The projection step is essential. A
dense range of $\theta$ alone would not yield \eqref{eq:lifter} in infinite
dimension. Lemma~\ref{lift} does not assert that the bounded operators on two
regions have a tensor-product dual estimate with the same constant.

\Needspace{15\baselineskip}\section{A local time filter with unequal frequency costs}\label{sec:filter}
We need a test in an arbitrarily small double cone. Its action on \emph{inputs} of
energy at most one should be uniformly bounded including outputs of arbitrarily high
energy. Its adjoint may cost a great deal on the vacuum. An abstract one-sided
density argument, as in Xu \cite[App.~D.3]{xu}, would suffice for existence. We give
an explicit filter and estimate its operator multiplier. Frequencies and times in
this section use the same rescaled units.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 5 (local time filter)}{result.5}
\begin{lemma}[local time filter]\label{filter}
Use $H$ in this section for any positive time generator with invariant vacuum and $P_K=\mathbf1_{[0,K]}(H)$.
Fix $p\ge1$, an integer $a>p+4$, $\kappa=1/4$, and $0<\eta\le1/4$. There are complex
time tests supported on $[-\eta,\eta]$ with transform $h(x)=\int e^{ixt}f(t)\,dt$,
such that the following hold for any point form $X$ with compatible bounded energy
rectangles. Set
\[
 A=\sup_{K\ge1} K^{-p}\|P_K X P_K\|,\qquad
 V=\sup_{K\ge1} K^{-p}\|P_K X^*\Omega\|.
\]
Assume $A<\infty$. Let $Y$ denote $X$ smeared only in time by $f$ at spatial position zero. Then
\begin{align}
 \|P_1 (Y-X)P_1\|&\le \tfrac13\|P_1 X P_1\|, \notag\\
 \|Y P_1\|&\le B_p A,\qquad
 \|Y^*\Omega\|\le D_{p,\eta} V .                         \label{eq:filters}
\end{align}
Here $B_p$ can be chosen independently of $\eta$ for a fixed choice of $a=a(p)$. In
these estimates smears may be taken as smooth time tests with arbitrarily small
additional support by passage to a limit. The last two norms mean the operators or
vectors on the indicated inputs, with the formal adjoint on the vacuum.
\end{lemma}

\begin{proof}[Proof. Construction of the filter]
Write $b=a\kappa/\eta$. On $-1<u<1$ use
\[
 w(u)=\frac{(1+u)^{a-1+ib}(1-u)^{a-1-ib}}
 {2^{2a-1}\operatorname{B}(a+ib,a-ib)},\qquad
 f(t)=\eta^{-1}w(t/\eta),
\]
zero outside. The beta value is positive by the gamma product and $h(0)=1$. In the
matrix element with output energy $E'$ and input energy $E$, the argument is
$x=E'-E$. Integration of $[(1-u^2)w]'=(-2au+2ib)w$ against the exponential yields
\begin{equation}
 xh''+2ah'+(\eta^2x+2a\kappa)h=0,\qquad h'(0)=-\kappa.       \label{eq:ode}
\end{equation}
The transform is entire and real on the real axis. For $h(x)=\sum c_jx^j$, $c_0=1,c_{-1}=0$, we have
\[
 j(j+2a-1)c_j=-2a\kappa c_{j-1}-\eta^2 c_{j-2}.
\]
Thus $\sum |c_j|t^j\le\exp(\kappa t+\eta^2t^2/(4a))$ for $t\ge0$, by summing the
coefficient inequality for the derivative. On the unit rectangle, multiplication by
$E'-E$ is the commutator with $H-1/2$, of operator map norm at most one. Use the
absolutely convergent series and $\exp(\kappa+\eta^2/(4a))-1<1/3$. This proves the
first bound in \eqref{eq:filters}.

\head{Positive frequencies.}
Let $x_0=(a-1)/\kappa$, $v=x^a h$ for $x>0$. Then
\[
 v''+qv=0,\qquad q(x)=\eta^2+2a\kappa/x-a(a-1)/x^2 .
\]
On $[x_0,\infty)$ we have $q'\le0$, $q\ge a\kappa/x$. The derivative of
$|v'|^2+q|v|^2$ is $q'|v|^2$. The starting value is bounded by the power series
majorant independently of $\eta$. Consequently $|v'|\le C_a$, $|v|\le C_a\sqrt x$, so
\begin{equation}
 \max(|h(x)|,|h'(x)|)\le C'_a(1+x)^{-a+1/2},\qquad x\ge0 .   \label{eq:hbound}
\end{equation}
Use the series on the missing compact interval, including down to $-2$ with $1+x$ replaced by $1+|x|$ there.

\head{Summation in operator norm.}
Fix a smooth cutoff $\chi$ equal to one on $[-1,1]$ and supported in $[-2,2]$. For
output in $[j,j+1)$ and input in $[0,1]$ it suffices to use $m_j(x)=\chi(x-j)h(x)$.
To see this for continuous spectrum, approximate the two restricted generators in
norm by spectral step functions with values in the respective bands. The multipliers
coincide on every resulting difference of energies. For each of the two integrable
kernels, dominated convergence in operator norm gives the original time integral. By
\eqref{eq:hbound} the convolution cost is bounded by
\[
 \|\check m_j\|_1\le 2^{-1/2}(\|m_j\|_2^2+\|m_j'\|_2^2)^{1/2}
 \le C_{a,\chi}(1+j)^{-a+1/2}.
\]
The first inequality uses Cauchy--Schwarz with $(1+t^2)^{-1}$ and Plancherel with
angular frequency. Sum squared norms over the mutually orthogonal output intervals.
One may take
\[
 B_p^2=\sum_{j\ge0}(j+1)^{2p}
             \sup_{0<\eta\le1/4}\tfrac12(\|m_j\|_2^2+\|m'_j\|_2^2).
\]
For the vacuum of the adjoint the multiplier is $\overline{h(-E')}$. Fixing $\eta$,
integration by parts $a-1$ times is allowed since the first $a-2$ endpoint
derivatives vanish and the next derivative is integrable. For $j=0$ take
$d_0=\|f\|_1$, and for $j\ge1$ take $d_j=\min(d_0,\|f^{(a-1)}\|_1 j^{1-a})$. Thus
$D_{p,\eta}^2=\sum_{j\ge0}(1+j)^{2p}d_j^2$ suffices. These formulas admit elementary
upper bounds from the majorant and the product rule. There is no assertion of a
small constant for the reverse sign.

We will convolve once more in time before applying these bounds to a bounded
observable. Convolution by a time probability density preserves the last two upper
bounds by averaging translates. On the first rectangle the additional change tends
to zero with the convolution radius by the centered commutator estimate above.\end{proof}

\Needspace{16\baselineskip}\section{From vacuum cancellation to energy rectangles}\label{sec:transfer}
The order of choice matters. We fix the target weight $p$ first, then the support of
the filter, then the spectral cancellation depth $m$.
\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 6 (deep cancellation)}{result.6}
\begin{lemma}[deep cancellation]\label{cancel}
Let $m\ge1$ be an integer and $A\in\mathcal M$ have
$\mathbf1_{[0,m)}(L)\theta(A)=0$. For $0<r\le1$, $t\ge1$ one has
\begin{equation}
 \|P^c_t \delta_r(A)\Omega\|+\|P^c_t \delta_r(A)^*\Omega\|
                         \le C_m(rt)^m\|A\| .                \label{eq:cancel}
\end{equation}
For every fixed $p\ge1$ there is a finite integer $m=m(p,D)$ such that this cancellation implies
\begin{equation}
                      \|\delta_r A\|_{[p]}
                           \le C_{p,D} r^{p/2}\|A\|.          \label{eq:deep}
\end{equation}
Neither the integer nor these constants depend on a multiplicity or the norm of a chosen lift.
\end{lemma}

\begin{proof}[Proof of \eqref{eq:cancel}]
For the flat projection $P_t=\mathbf1_{[0,t]}(H)$, set $u=1/t$. If $r\le u$, Lemma~\ref{modular} gives
\[
 e^{-uH}\delta_r(A)\Omega=U(D_u)W(r/u)^L\theta(A),\qquad
 \|P_t\delta_r(A)\Omega\|\le e(rt)^m\|A\|.
\]
For $rt>1$ use the operator norm. For the cylinder projection split at flat energy
$t$ and then into dyadic flat bands starting at $2^j t$, $j\ge0$. The norm of
$P^c_t$ on the latter is at most $C_m 2^{-j(m+1)}$ by \eqref{eq:liepow} with $m+1$
and adjunction. This sums against the flat bound. Use $J$ for the adjoint.

\head{The time filter at a moving width.}
Normalize $\|A\|\le1$, set $Z=\delta_r A$, $N=\|Z\|_{[p]}$. Take $1\le t\le
r^{-1/2}$, and in Lemma~\ref{filter} in units $L/t$ set
\[
                  \eta=\frac{\gamma_p}{1+\log t}.
\]
Use also a compact nonnegative smooth probability convolution in scaled time of
radius $\eta$, a fixed profile rescaled. Write $Y$ for the resulting time average of
$Z$. Take $\gamma_p\le 1/8$. The additional multiplier changes the unit-rectangle estimate to
\[
        \|P^c_t Y P^c_t\|\ge \tfrac12 \|P^c_t ZP^c_t\|,
                   \qquad \|Y P^c_t\|\le B_p t^p N.
\]
For the first bound, on the band the extra average changes the filtered block by at
most $\eta$ times its norm by centering the generator. That block already has norm
at most $4/3$ times the original. The second bound holds by averaging the time
translates and by Lemma~\ref{filter} with the rescaled supremum at most $t^p N$.

The radius in cylinder units is at most $2r+2\eta/t$. The condition $2\sqrt
r(1+|\log r|/2)\le\gamma_p$ guarantees $2rt\le\eta$ uniformly on this range of $t$.
Thus Lemma~\ref{cyl} bounds the deviation of a local projection by at most
$C_D\sqrt{\gamma_p(1+|\log\gamma_p|)}$
even at $d=2$, using $3\eta(1+|\log(3\eta/t)|)\le C\gamma_p(1+|\log\gamma_p|)$.
Choose $\gamma_p$ so the square root of the deviation times $B_p$ is at most $1/12$.
No $m$ has yet entered the choice.

For the adjoint vacuum we need the full cost of the filter. Put $y=a\kappa/\eta$ in
Lemma~\ref{filter}. The gamma recurrence gives
\[
 \|f\|_1=\frac{\Gamma(a)^2}{|\Gamma(a+iy)|^2}
 =\frac{\sinh(\pi y)}{\pi y}
    \prod_{j=1}^{a-1}\frac{j^2}{j^2+y^2}
 \le e^{\pi y}\le e^{K_p}t^{K_p},
 \qquad K_p=\pi a\kappa/\gamma_p .
\]
Thus this exponent is fixed before the choice of $m$. The extra smooth convolution
has transform decaying faster than any inverse power beyond $t/\eta$. Split the
adjoint vacuum into the band up to $t/\eta$ and its dyadic successors. Using
\eqref{eq:cancel} and inverse power $m+1$ there gives
\[
            \|Y^*\Omega\|\le C_{p,m}t^{K_p}(rt/\eta)^m
              \le C'_{p,m} r^{(m-K_p)/2}(1+|\log r|)^m.
\]
Now choose $m>K_p+p+1$. This is at most $C''_{p,m}r^{p/2}$. The derivatives of the
extra probability density affect this last constant, never $B_p$ or $K_p$.

\head{Absorption.}
For $N>0$ put $\alpha=t^p N/12$ and take the local projection
$Q=\mathbf1_{(\alpha^2,\infty)}(YY^*)$. Write $\epsilon$ for the deviation bound of
Lemma~\ref{cyl} on its localization cone. Then
\[
 \|(1-Q)Y\|\le\alpha,\quad
 \|F_tQ\|\le\sqrt{\omega(Q)+\epsilon}
 \le\alpha^{-1}\|Y^*\Omega\|+\sqrt{\epsilon}.
\]
Split $Y=(1-Q)Y+QY$ and use $\|Y F_t\|\le B_p t^pN$ with $B_p\sqrt\epsilon\le1/12$. This gives
\[
 \tfrac12 t^{-p}\|P^c_t ZP^c_t\|
        \le N/6 +12B_p t^{-p}\|Y^*\Omega\| .
\]
Above $r^{-1/2}$ the defining weighted norm is bounded simply by $r^{p/2}$ since $Z$
is a contraction. Taking the supremum proves \eqref{eq:deep}. The zero case is
immediate. Enlarge the constant on the initial range of radii away from zero.\end{proof}

The dimension-dependent loss in Lemma~\ref{cyl} has now been absorbed into the
choice of $m$. In particular, the proof in two spatial dimensions uses the cylinder
estimate throughout.

\Needspace{7\baselineskip}\section{A state-field map on spectral intervals}
\label{sec:packets}

\Needspace{6\baselineskip}
\pdfbookmark[2]{Proposition 7 (forms and the local expansion)}{result.7}
\begin{proposition}[forms and the local expansion]\label{forms}
There is a linear map $v\mapsto X_v(0)$ on $V$. For $v\in V_b$ and $p>2b$, $p\ge1$,
\begin{align}
   \|X_v(0)\|_{[p]}&\le C_{b,p}\|v\|,&
   X_v(0)^*&=X_{Jv}(0),                                    \label{eq:packet}\\
   e^{-uH}X_v(0)\Omega&=U(D_u)W u^{-L}v \quad(u>0),&
    \delta_\lambda X_v(0)&=X_{\lambda^L v}(0)\quad(\lambda>0).
                                                               \label{eq:heatpacket}
\end{align}
The adjoint here is the form adjoint. If $A\in\mathcal M$ and $k>0$, there is $q=q(k,D)<\infty$ such that
\begin{equation}
    \left\|\delta_r A-X_{r^L\,\mathbf1_{[0,k)}(L)\theta(A)}(0)\right\|_{[q]}
                       \le C_k r^k \|A\|,\quad 0<r\le1.     \label{eq:packetexp}
\end{equation}
This is an expansion uniform across theories, with one Hilbert vector for the whole low interval.
\end{proposition}

\begin{proof}
Choose $m>b$ at the depth of Lemma~\ref{cancel} for $p$, raising it if needed. For
every $0<r\le1$ choose a lift $A_r$ by Lemma~\ref{lift} with
\[
       \mathbf1_{[0,m)}(L)\theta(A_r)=r^{-L}v,\qquad
                \|A_r\|\le C_m r^{-b}\|v\|.
\]
Compare $\delta_r A_r$ with $\delta_{\lambda r}A_{\lambda r}$ for
$1/2\le\lambda\le1$. The low interval of $\theta(A_r-\delta_\lambda A_{\lambda r})$
is exactly zero by \eqref{eq:theta}. Its operator input has norm at most
$C_m(1+2^b)r^{-b}\|v\|$. By Lemma~\ref{cancel} the difference of the two
approximants in $[p]$ is bounded by $C r^{p/2-b}\|v\|$. The space of compatible
bounded rectangles with finite $[p]$ norm is complete by taking limits on each
rectangle. Summing the geometric majorant along $r, r/2,\ldots$ gives a limit. Any
intermediate radius is compared with the next larger dyadic one by the same bound.
Hence the full family converges with
\begin{equation}
          \|\delta_r A_r-X_v(0)\|_{[p]}
                 \le C_{b,p} r^{p/2-b}\|v\| .               \label{eq:packetrate}
\end{equation}
Adding any lifts with the same growth costs, or changing them with a fixed larger
constant, gives the corresponding estimate by the same proof. In particular
subtraction proves independence of the lifts and linearity, even though the choices
are nonlinear. Different choices of $m,p$ and of a larger band are compared by
taking lifts to a common higher depth with growth controlled by the \emph{actual}
original band. Equality on energy rectangles suffices. At $r=1$ we get
\eqref{eq:packet}. Use $J$ for the adjoints.

Every such compatible family gives a continuous form on $\Dom$. Indeed the block
between the unit intervals indexed by $j,k\ge0$ has norm at most $(1+j+k)^p$ times
the rectangle norm. The double sum on smooth arguments converges absolutely by two
graph weights of order greater than $p+1$. This also gives continuity of the passage
from rectangle norm to forms.

For the vacuum use \eqref{eq:wh} after taking out $D_u$. On the low interval exactly
$u^{-L}v$ enters. The tail from $[m,\infty)$ costs at most $(r/u)^m C_m r^{-b}\|v\|$
for $r\le u$. The left side converges weakly on smooth tests: the multiplier
$e^{-uH}$ there can be implemented by a Schwartz time kernel whose transform agrees
with $e^{-ux}$ on a neighborhood of $[0,\infty)$. Translation has only polynomial
graph cost. This proves the heat identity, as a distribution on group-smooth vectors
with an actual Hilbert vector on the right. For dilations $\delta_{\lambda r} A_r$
is an admissible approximant for $\lambda^L v$ at radius $\lambda r$ for fixed
$\lambda>0$. The action of a fixed group element on both smooth arguments is
continuous, which proves the second identity of \eqref{eq:heatpacket}.

\Needspace{12\baselineskip}
For \eqref{eq:packetexp} first take $p>2k$, $p\ge1$, then $m>k$ as in
Lemma~\ref{cancel}. Choose $q\ge p$ with $q/2>m+k$ and depth $M>m$ for $q$. Lift
$v_0=\mathbf1_{[0,m)}(L)\theta(A)$ to $B$ through depth $M$ with $\|B\|\le
C_M\|v_0\|$. The difference $A-B$ is canceled below $m$, so $\delta_r(A-B)$ costs
$O(r^{p/2})\|A\|$ in $[q]$. Apply \eqref{eq:packetrate} with $b=m$, exponent $q$,
and target $w_r=r^L v_0$. Here $B$ is a valid lift at radius $r$ because
\[
             \|B\|\le C_M\|v_0\|\le C_M r^{-m}\|w_r\|.
\]
The rate is uniform in this target, by comparison to the dyadic sequence of lifts
for the same fixed $w_r$ at all smaller radii. The error is at most $C
r^{q/2-m}\|A\|$. Finally the part of $w_r$ with dimension at least $k$ has norm at
most $r^k\|A\|$, so \eqref{eq:packet} permits its removal. \end{proof}

\Needspace{7\baselineskip}\section{The Lie action and uniqueness at a point}
\label{sec:lie}
We give a direct calculation of how local components transform. It also fixes the
normalization of vacuum vectors. Let $\mathrm dU$ denote the skew differential on
the real Lie algebra and its complex-linear extension. Use the matrices
$X_\tau,X_k,X_D,X_L$ of the time subgroup corresponding to $\tau_t,k_t,D_{e^t}$ and
the rotation with angular parameter $t$, so
\[
 X_\tau=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 X_k=\begin{pmatrix}0&0\\-1&0\end{pmatrix},\quad
 X_D=\tfrac12\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 X_L=\tfrac12(X_\tau+X_k).
\]
Thus $\mathrm dU(X_L)=iL$. Put $c=b_{i\pi/2}$ in the complexified adjoint group.
Only its action on the Lie algebra is needed.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 8 (triangular heat factor)}{result.8}
\begin{lemma}[triangular heat factor]\label{tri}
On $V_b$ the operator $W$ is bijective onto $V_b$, with a uniformly bounded inverse
at fixed $b$. More precisely put
\[
             T=\mathrm dU\big(X_D+i(X_k-X_L)\big).
\]
Then $[L,T]=-T$ on $V$, and
\begin{equation}
                   W|_V=2^{-L}\exp(T/2)|_V .                \label{eq:tri}
\end{equation}
In particular $Wv=2^{-h}v$ on a lowest vector of dimension $h$ for the time subgroup.
\end{lemma}

\begin{proof}
The bracket follows by multiplying the displayed matrices. The operator $T$ lowers
by one and is nilpotent on each fixed $V_b$. On that band let $C=-L+T=\mathrm
dU(X_D+iX_k)$. For $s\ge0$, $t=\log(1+s)$, differentiate
\[
                   U(D_{e^{-t}})\exp(tC)v .
\]
The result is $-K$ applied to this vector, using
$\operatorname{Ad}(D_{e^{-t}})X_k=e^t X_k$
and $dt/ds=e^{-t}$. The solution is $e^{-sK}v$ by positivity and uniqueness, or by
differentiating the norm of the difference squared. Hence
$U(D_{e^t})e^{-sK}v=\exp(tC)v$. The bracket gives
$\exp(tC)=e^{-tL}\exp((1-e^{-t})T)$, by differentiation. Set $s=1$. Bounded
invertibility on each band follows from the exponential of a bounded operator there.
\end{proof}

\Needspace{10\baselineskip}
\head{A second derivation of the scaling identity.}
One can also recover \eqref{eq:theta} from \eqref{eq:wh} and \eqref{eq:tri} alone.
Write $A_D=\mathrm dU(X_D)$. Since $T=A_D+H-L$ and $[L,T]=-T$, the triangular
formula gives $WL=(L+T)W=(A_D+H)W$ on $V$. For $v\in V$ and $s\ge0$ differentiate
\[
       Y(s)=U(D_{e^s})W e^{-sL}v .
\]
The band bounds justify the differentiation. We obtain $Y'(s)=-e^s H Y(s)$, hence
$Y(s)=e^{-(e^s-1)H}Wv$ by uniqueness for the positive generator. Taking $r=e^{-s}$
and extending the bounded operators by density gives
\[
       W r^L=U(D_r)e^{-(r^{-1}-1)H}W .
\]
On $\theta(A)$ the right side becomes $e^{-H}\delta_r(A)\Omega$ by \eqref{eq:wh} and
dilation covariance. Another application of \eqref{eq:wh} and injectivity of $W$
give \eqref{eq:theta}. This argument uses only the time subgroup computation in
Lemma~\ref{tri}, which is independent of the lifting and cancellation estimates.

\head{Uniqueness from the vacuum.}
Let $Y$ be a continuous form on two group-smooth vectors at the origin which
commutes in the form sense with all bounded group-smoothed operations in a fixed
small strictly spacelike cone. For clarity this means
\[
                    Y(\xi,B\eta)=Y(B^*\xi,\eta).
\]
If $Y(\xi,\Omega)=0$ for all smooth $\xi$, then $Y=0$. Indeed $B\Omega$ spans a
dense space even in the group-smooth topology. Use a smaller cone with a margin and
ordinary local cyclicity, smooth its operations with arbitrarily narrow group
convolutions and apply a further small cylinder-time convolution. Such a convolution
maps Hilbert norm continuously to all fixed energy graph norms. An approximate
identity in time converges in these norms on a smooth input. The products of
smearings remain in the cone, giving the claim. Each $X_v(0)$ commutes this way by
its defining bounded approximants. Each infinitesimal commutator with a Lie
generator does too. For fixed such $B$ first conjugate the form by a small group
element. The transformed approximants are still spacelike to $B$, so one can
differentiate the commuting form identity at zero.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Proposition 9 (infinitesimal covariance)}{result.9}
\begin{proposition}[infinitesimal covariance]\label{inf}
For every real Lie generator $Y$, as forms on group-smooth vectors,
\begin{equation}
         [\mathrm dU(Y),X_v(0)]=X_{\mathrm dU(\operatorname{Ad}c\,Y)v}(0).
                                                                 \label{eq:liefield}
\end{equation}
In particular translations give the derivatives of the fields. The label operators
for the stabilizer of the origin preserve each $V_b$, with bounds independent of the
theory there.
\end{proposition}

\begin{proof}
On group-smooth vectors and also the dual distributions one has
\[
                e^{-H}\mathrm dU(Y)
              =\mathrm dU(\operatorname{Ad}\tau_i\,Y)e^{-H}.
\]
To justify the complex argument use a Schwartz time kernel with Fourier multiplier
equal to $e^{-p}$ in a neighborhood of $[0,\infty)$ and rapidly decreasing also at
negative infinity. The real translation identity involves a polynomial in time
through $\operatorname{Ad}\tau_t$. Integrate it. Multiplication by $t^j$
differentiates the multiplier $j$ times with the factor $i^{-j}$ in our convention.
On the positive spectrum this gives precisely $i^j e^{-p}$. On the dual the same
argument follows by pairing with group-smooth tests, whose translates have
polynomial cost in each graph norm. This heat action is injective there. Indeed,
take $\chi\in C^\infty_c(\mathbb R)$ equal to one near the origin. For $\xi\in\Dom$,
\[
 \chi(H/n)\xi=e^{-H}g_n(H)\xi,\qquad g_n(x)=e^x\chi(x/n).
\]
Both spectral multipliers preserve $\Dom$ by the Schwartz kernel estimate. The left
side converges to $\xi$ in every graph seminorm by rescaling the kernel and using
the polynomial translation bound. Thus $e^{-H}\Dom$ is dense in $\Dom$ and the
transpose on its continuous antidual is injective.

By Lemma~\ref{tri} and the finite spectral transfer,
\[
     W^{-1}\mathrm dU(\operatorname{Ad}\tau_i\,Y)W
                  =\mathrm dU(\operatorname{Ad}c\,Y)
                  \quad\hbox{on } V.
\]
For detail differentiate the conjugation by $\exp(tC)$, on a band enlarged by one
for the output. All generators here are bounded between the indicated bands. This
gives conjugation on the Lie algebra by $\exp(t(X_D+iX_k))$. At $t=\log 2$ this
matrix is $D_2 k_i$. The identity $\tau_i=D_2 k_i\,c$ is exactly the endpoint
factorization in Lemma~\ref{modular}. The adjoint equality also holds on the full
conformal Lie algebra by the time subgroup action.

Apply $e^{-H}$ to the two vacuum distributions in \eqref{eq:liefield}. The vacuum is
invariant and \eqref{eq:heatpacket} gives the same vector on both sides, by this
conjugation. Use injectivity and the point uniqueness just proved. This establishes
the commutator identity.

Finally $\operatorname{Ad}c\,X_D=-iX_L$ by the matrices. In the stabilizer algebra
the eigenvalues of $\operatorname{ad}X_D$ are zero on the Lorentz and dilation
generators and $-1$ on the special conformal generators. Hence the label operators
preserve or lower energy. Translations have weight $+1$. Their bounds on $V_b$
follow from the Lie estimates.\end{proof}

The argument also supplies a criterion to identify fields from an existing
realization. If a continuous point form on the smooth domain has the indicated
bounded-operation locality, and its damped vacuum vector is $Wv$, it equals the
reconstructed $X_v(0)$. Without the locality or domain property the assertion needs
another argument.

\Needspace{7\baselineskip}\section{Local operators and recovery of the net}\label{sec:local}
\head{From the Lie algebra to the local rule.}
For a stabilizer generator $Y$, the operator $B_Y=\mathrm dU(\operatorname{Ad}c\,Y)$
is bounded on $V_b$. Thus $e^{tB_Y}$ is defined there, uniformly bounded on fixed
compact time sets. By \eqref{eq:liefield} differentiating
$\operatorname{Ad}U(\exp(tY)) X_{\exp(-tB_Y)v}(0)$
on smooth arguments gives zero. The stabilizer is connected in our covering
geometry. Indeed the cylinder $\mathbb R\times S^{D-1}$ is simply connected, the
full connected action is transitive and the stabilizer is the fiber of the orbit
bundle. This gives the assertion by the homotopy sequence. Finite products therefore
give a representation $R$ of the stabilizer on $V_b$, well-defined by injectivity of
$X$ from \eqref{eq:heatpacket}. Products in local coordinates show that it is smooth
in operator norm with uniform estimates for all derivatives on fixed compact sets.
Write $s(x)$ for a smooth local section carrying the chosen origin to $x$ and put
$X_v^s(x)=\operatorname{Ad}U(s(x))X_v(0)$. In another section $s'$ the transformation is
\[
 \operatorname{Ad}U(g)X_v^s(x)
  =X^{s'}_{R(s'(gx)^{-1}g s(x))v}(gx).
\]
The element inside $R$ fixes the origin. The compact-support smearing convention
uses test densities, so change of variables includes the Jacobian. It also proves
that changing a local section of the group just changes the label by a smooth family
of bounded linear maps.

The Lorentz subalgebra commutes with dilations. Its complexified action through
$\operatorname{Ad}c$ identifies its complexification with the complexified spatial
rotation algebra on the cylinder, since it centralizes $X_L$ and is semisimple of
the right dimension. Explicitly the complex centralizer is
$\mathbb C X_L\oplus\mathfrak{so}(D,\mathbb C)$
in $\mathfrak{so}(2+D,\mathbb C)$. On $V_b$ the compact rotation generators are
bounded. There are only finitely many irreducible rotation types there, since their
highest weights on a fixed Cartan are bounded and lie on the weight lattice. Each
vector lies in a finite-dimensional rotation-invariant subspace even with infinite
multiplicities, by expanding its finitely many components with respect to a basis in
each representation factor. The complexified action and hence the connected Lorentz
group preserve this subspace. In this definite sense one obtains finite-component
Poincar\'e fields. The number of distinct labels in the entire system need not be finite.

\head{Variable labels, products and algebras.}
Work first in small cylinder frames $s(t,n)$ obtained by a spatial rotation carrying
the north pole to $n$, followed by cylinder time translation by $t$. Use smooth
compact tests with values in $V_b$. For the block between unit energy intervals
$j,k$ the bound on the smeared operator is
\[
 C_{b,m,p}(1+j+k)^p(1+|j-k|)^{-m}
                \sum_{\ell\le m}\|\partial_t^\ell f\|_{L^1(V_b)}
            \qquad (p>2b,\ p\ge1).
\]
Indeed before time conjugation the form matrix is a bounded linear function of its
label by Proposition~\ref{forms}. Factor out $\exp(it(j-k))$, and differentiate the
remaining conjugations on intervals of length one. Integrate by parts. The rotation
matrices in this frame are unitary and commute with $L$. For a variable label the
integral can first be taken for simple finite sums of test functions times constant
labels. Pass to smooth compact tests in the displayed seminorms using finite-rank
projections on the compact images of all required derivatives. This also justifies
the use of the section changes above.

\Needspace{13\baselineskip}
\head{The common domain.}
Let $\Pi_j=\mathbf1_{[j,j+1)}(L)$ and denote the smear by $T(f)$. For a desired
output weight $s\ge0$, the inequality
\[
 (1+j)^s(1+j+k)^p
 \le 2^p(1+k)^{s+p}(1+|j-k|)^{s+p}
\]
and the summability of $(1+|j-k|)^{s+p-m}$ for $m>s+p+1$ give, by convolution on $\ell^2$,
\[
 \|(1+L)^s T(f)\xi\|
 \le C\sum_{\ell=0}^m\|\partial_t^\ell f\|_{L^1(V_b)}
              \|(1+L)^{s+p}\xi\| .
\]
This proves continuity on $\Dom$ and gives continuity of finite products by
iteration. The form adjoint has label $Jv$ in the same real group frame, with the
scalar test conjugated. Its domain contains $\Dom$, hence the smear is closable.

For fixed $v$ transport the bounded approximants $\delta_r A_r$ of
Proposition~\ref{forms} by the same cylinder frames and smear with a scalar test.
Their difference from the limiting smear satisfies the preceding graph estimates
with an extra factor $O(r^{p/2-b})$, since the proof uses only the initial rectangle
bound and time differentiation of the test and bounded residual phases. Each
approximant belongs to the algebra of any prescribed open cone containing the
compact support once $r$ is sufficiently small. This follows by uniform localization
on the support and weak integration. Products converge on $\Dom$ by the graph
estimates. For spacelike separated compact supports the bounded approximants commute
for sufficiently small $r$. Thus their limiting products commute on $\Dom$. Finite
sums followed by the test approximation above give the same result for variable
labels. This order avoids assuming measurable or linear dependence of the lifts on a
variable label.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 10 (affiliation)}{result.10}
\begin{lemma}[affiliation]\label{aff}
For compact support in a cone $O_1$, the closure of $T(f)$ from $\Dom$ is affiliated with $\mathcal M(O_1)$.
\end{lemma}

\begin{proof}
Let $B$ be bounded in a strictly interior subcone of the opposite cone. Convolve $B$
with a smooth approximate identity of small compact support on the covering
conformal group. The resulting $B_j$ and their adjoints converge strongly to $B$ and
$B^*$, stay spacelike to the test support, and preserve $\Dom$ by norm
differentiability under cylinder time. For a finite sum of fixed labels commute
$B_j$ through the bounded approximants, then pass to the limit on $\Dom$. The graph
estimate extends the result to variable labels. Thus $B_j\oplus B_j$ preserves the
initial graph, as does $B_j^*\oplus B_j^*$.

For each fixed $j$ take the graph closure first. Its orthogonal projection commutes
with both diagonal actions, hence with their strong limits. By the commutant
hypothesis this projection commutes with the diagonal action of all of $\mathcal
M(O_1)'$. This is affiliation. No invariance of the initial smooth domain under an
arbitrary element of that commutant has been presumed.\end{proof}

\head{Flat translation charts.}
The change from cylinder to flat translation sections on a fixed compact patch uses
the smooth label maps above. For a Schwartz test use a smooth partition into
translates of a patch of fixed size with uniformly bounded derivatives and bounded
overlap. Translate each term back to the fixed patch. The polynomial graph cost of
the translations on both arguments is summable against rapid decay of the test and
its derivatives. At each output seminorm the input loss stays fixed. This gives
tempered operator-valued distributions on $\Dom$. Iterating the estimates and
applying the Schwartz kernel theorem gives tempered vacuum distributions at every
fixed order. Translation covariance and the spectral condition come from $U$.

\Needspace{6\baselineskip}
\pdfbookmark[2]{Lemma 11 (local one-field density)}{result.11}
\begin{lemma}[local one-field density]\label{density}
In each nonempty open patch, the vectors $T(f)\Omega$ span a dense subspace as the
supported tests and finite-band labels vary.
\end{lemma}

\begin{proof}
First work globally in one Minkowski chart. Convolve the vacuum distribution of a
constant flat label in time by a Schwartz kernel with multiplier $e^{-x}$ near
$[0,\infty)$, as in Proposition~\ref{inf}. The resulting vector at the spatial
origin is $Wv$ by \eqref{eq:heatpacket}. A spatial approximate identity gives
averages of translates of $Wv$, converging in Hilbert norm by strong continuity.
These are genuine one-field vectors. Lemma~\ref{tri} gives $\bigcup_b WV_b=V$, which is dense.

Now suppose a vector annihilates all one-field vectors in an open patch in this
chart. Pair it with translated smears of each fixed flat label. For any test of
sufficiently small compact support the resulting function of the translation
vanishes on an open set of translations fitting the support inside the patch. On a
line in a future timelike direction it is a continuous boundary value, holomorphic
on the upper half-plane, by the positive translation spectrum applied to the smeared
vacuum vector. Vanishing on an interval forces vanishing along the line. Starting
with an open parallelepiped, iterate along a basis of future timelike directions.
The function vanishes everywhere. A partition of unity and Schwartz continuity give
vanishing against all tests in the chart. The global argument gives the conclusion.
A conformal change of patch preserves this reasoning because variable labels are
allowed.\end{proof}

\Needspace{6\baselineskip}
\pdfbookmark[2]{Proposition 12 (equality of local algebras)}{result.12}
\begin{proposition}[equality of local algebras]\label{recover}
Let $\mathcal F(O_1)$ be generated by the bounded transforms $S(1+S^*S)^{-1/2}$ of
the closures $S$ of all the above smears supported in $O_1$, and their adjoints. Then
\[
                      \mathcal F(O_1)=\mathcal M(O_1).
\]
\end{proposition}

\begin{proof}
Lemma~\ref{aff} gives inclusion. Each closed smear is affiliated with $\mathcal
F(O_1)$ by the bounded transform characterization. Its bounded polar truncations
applied to $\Omega$ converge to $S\Omega$, so Lemma~\ref{density} makes $\Omega$
cyclic for $\mathcal F(O_1)$. The point transformation rule carries compact smears
to compact smears with smooth labels in the same band, also for the inverse
transformation. The common domain is invariant under the group, so unitary
conjugation transports their graph closures as well. In particular the geometric
modular group of $\mathcal M(O_1)$ preserves $\mathcal F(O_1)$.

By Takesaki's theorem \cite{takesaki} a vacuum-preserving conditional expectation
from $\mathcal M(O_1)$ onto $\mathcal F(O_1)$ exists. On vacuum vectors it acts by
projection onto $\overline{\mathcal F(O_1)\Omega}$, which is all of $\mathcal H$.
Separation for $\mathcal M(O_1)$ makes this expectation the identity.\end{proof}

\Needspace{10\baselineskip}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Let $\mathcal N$ be generated just by the closed constant-component smears in
time-independent spatial rotation frames, using the same bounded transform
convention. Fix $B\in\mathcal N'$ and a compact test support strictly inside $O_1$
in one frame. For small $s$ the translates of $B$ by cylinder time commute in the
graph sense with all constant-component smears on this smaller support. Indeed the
oppositely shifted smears are still constant-component smears inside $O_1$. Average
these translates of $B$ against a time approximate identity. The diagonal action
preserves each closed graph and its orthogonal complement, so the averages do too.
The averages and their adjoints preserve $\Dom$ and commute there with the constant
smears. By the graph estimate they commute there also with the variable-label
limits, and likewise for finite sums on a finite cover of the support. As in
Lemma~\ref{aff} pass to the graph closure before taking the strong limit of the
averages. Every variable smear is therefore affiliated with $\mathcal N$.
Proposition~\ref{recover} gives equality.\end{proof}

In a general flat frame the generation statement allows variable labels.

\phantomsection
\end{document}